\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage{orcidlink}
\hypersetup{
  pdftitle={The last primes in a random least common multiple: completion, compound Poisson limits and the end of normality},
  pdfauthor={Muhamad Wakid},
  pdfkeywords={random least common multiple, coupon collector, compound Poisson limit, Kolmogorov distance, Euler totient}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate,1]{label=\textup{(\alph*)}, leftmargin=2.2em}

\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\PH}{\mathcal{H}}
\newcommand{\PL}{\mathcal{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dK}{d_{\mathrm K}}
\newcommand{\li}{\operatorname{li}}
\DeclareMathOperator{\Var}{Var}

\begin{document}

\begin{center}
{\LARGE The last primes in a random least common multiple\par}
\vspace{6pt}
{\large Completion, compound Poisson limits and the end of normality\par}
\vspace{14pt}
{\large Muhamad Wakid\,\orcidlink{0009-0008-6274-778X}\par}
\end{center}
\vspace{4pt}

\begin{abstract}
Let $L_k$ be the least common multiple of $k$ independent uniform draws from $\{2,\ldots,M\}$, and let $C_M$ be the first time that $L_k=\operatorname{lcm}(1,\ldots,M)$. Let $n_M$ count the primes in $(M/2,M]$ and let $\nu_M$ count all prime powers there, including primes. For each prime $p$ in this interval, let $T_p$ be its first arrival time. The point process of pairs $(T_p/M-\log n_M,p/M)$ converges in law to a Poisson process with intensity $2e^{-x}\,dx\,du$ on $\mathbb{R}\times[1/2,1]$. In particular, $C_M/M-\log n_M$ converges to the standard Gumbel law. We determine the sharp Kolmogorov error for two centerings. It is asymptotic to $2(2-\sqrt{2})/(e\sqrt{M})$ with centering $\log n_M$, owing to prime squares, and to $c_*(\log M)/M$ with centering $\log\nu_M$, where $c_*=0.805579\ldots$.

Let $\lambda_k$ be the expected number of primes in $(M/2,M]$ that do not divide $L_k$. Combining our results with earlier work for $k=O(M)$, we show that the standardized logarithm of $\varphi(L_k)/L_k$ is asymptotically normal if and only if $k\to\infty$ and $\lambda_k\to\infty$. When $k/M\to\infty$ and $\lambda_k\to\infty$, its Kolmogorov distance to the standard normal law is asymptotic to $1/(8\sqrt{\pi\lambda_k})$. If $\lambda_k\to\lambda\in(0,\infty)$, the limit is the standardized form of a compound Poisson sum with intensity $\lambda$ and jumps $1/U$, where $U$ is uniform on $[1/2,1]$. If $\lambda_k\to0$, the standardized logarithm converges to zero in probability.
\end{abstract}



\section{Introduction}\label{sec:intro}

Let $M\ge4$ be an integer, let $X_1,X_2,\dots$ be independent and uniform on $\{2,\dots,M\}$, and put $L_k:=\lcm(X_1,\dots,X_k)$ and
\[
Y_k:=\frac{\varphi(L_k)}{L_k}=\prod_{p\mid L_k}\Bigl(1-\frac1p\Bigr).
\]
As $k$ grows, $Y_k$ decreases to its final value $P_M:=\prod_{p\le M}(1-1/p)$, which it reaches when every prime up to $M$ divides one of the draws. In~\cite{W} we studied $Y_k$ for $k=O(M)$. There $\log Y_k$ is asymptotically normal as soon as $k\to\infty$, and for $k$ of order $M$ its distance to the normal law has the exact order $\sqrt{\log M/M}$. Normality cannot persist for ever, because $Y_k$ is eventually constant. This paper answers the question, raised in~\cite[Section~8, Question~2]{W}, of what happens when $k/M\to\infty$.

The answer is decided by the primes in $(M/2,M]$. Such a prime $p$ has only one multiple in the sampling range, namely $p$ itself, so these are the hardest primes to collect. Put
\begin{equation}\label{eq:lambda}
\PH:=\{p\text{ prime}:M/2<p\le M\},\qquad n=n_M:=|\PH|,\qquad\lambda_k:=n\Bigl(1-\frac1{M-1}\Bigr)^k .
\end{equation}
Thus $\lambda_k$ is the expected number of primes of $\PH$ that do not divide $L_k$. By the prime number theorem $n=\frac M{2\log M}\bigl(1+O(\frac1{\log M})\bigr)$, so $\lambda_k\sim\frac M{2\log M}e^{-k/M}$ when $k=o(M^2)$.

\subsection{The last primes}

For a prime $p\le M$ let $T_p:=\min\{i:p\mid X_i\}$ be the number of draws until $p$ appears. No draw is divisible by two primes of $\PH$, so the times $T_p$, $p\in\PH$, are distinct.

\begin{theorem}[Arrival of the last primes]\label{thm:process}
As $M\to\infty$, the point process
\[
\Xi_M:=\sum_{p\in\PH}\delta_{(T_p/M-\log n_M,\;p/M)}
\]
converges in law to a Poisson process $\Xi$ with intensity $2e^{-x}\,dx\,du$, in the vague topology on $(-\infty,\infty]\times[\frac12,1]$. Moreover, for every fixed $x\in\RR$ the following holds with probability tending to $1$: every prime power $p^a\le M$ with $p\notin\PH$ divides $L_k$ for all $k\ge M(\log n_M+x)$.
\end{theorem}

Let $C_M:=\min\{k:L_k=\lcm(1,\dots,M)\}$ be the completion time, and let $p^*$ be the prime with the largest arrival time $T_p$, $p\le M$ (the largest such prime in case of a tie). Let $T^{(1)}>T^{(2)}>\cdots$ be the times $T_p$, $p\in\PH$, in decreasing order. We write $\gamma_{\mathrm E}$ for Euler's constant.

\begin{corollary}\label{cor:completion}
As $M\to\infty$ the following hold.
\begin{enumerate}
\item $C_M/M-\log n_M$ converges in law to the Gumbel law with distribution function $e^{-e^{-x}}$. Moreover $\EE C_M=M(\log n_M+\gamma_{\mathrm E}+o(1))$ and $\Var C_M\sim\frac{\pi^2}6M^2$.
\item $p^*/M$ converges in law to the uniform distribution on $[\frac12,1]$, and $p^*/M$ and $C_M/M-\log n_M$ are asymptotically independent.
\item For fixed $r$, the scaled waiting times $(T^{(j)}-T^{(j+1)})/M$, $1\le j\le r$, converge jointly in law to independent exponential variables with means $1,\frac12,\dots,\frac1r$.
\end{enumerate}
\end{corollary}

Here $\log n_M=\log M-\log\log M-\log2+O(1/\log M)$. To see every integer of the range takes about $M\log M$ draws, so the least common multiple is complete about $M\log\log M$ draws earlier. Part (b) has an exact version. A permutation of the primes of $\PH$ changes neither the law of the draws nor $C_M$, so for every $M$ the last prime of $\PH$ to arrive is uniformly distributed on $\PH$ and independent of $C_M$.

The next theorem gives the speed of convergence in (a). It depends on whether one counts primes or prime powers.

\begin{theorem}[Speed of convergence]\label{thm:speed}
Let $\nu_M$ be the number of prime powers $p^a$, $a\ge1$, in $(M/2,M]$. As $M\to\infty$ the following hold.
\begin{enumerate}
\item With $c_*:=\max_{y\ge0}\bigl|\frac32y-\frac{13}6y^2\bigr|e^{-y}=0.8055\dots$,
\[
\sup_{x\in\RR}\Bigl|\PP\bigl(C_M\le M(\log\nu_M+x)\bigr)-e^{-e^{-x}}\Bigr|=\frac{\log M}M\Bigl(c_*+O\Bigl(\frac{\log\log M}{\log M}\Bigr)\Bigr).
\]
\item $\displaystyle\sup_{x\in\RR}\Bigl|\PP\bigl(C_M\le M(\log n_M+x)\bigr)-e^{-e^{-x}}\Bigr|\sim\frac{2(2-\sqrt2)}{e\sqrt M}.$
\end{enumerate}
\end{theorem}

A prime power in $(M/2,M]$ has no other multiple in the range. It is therefore as hard to collect as a prime of $\PH$, and $\nu_M$ is the right number to count. The difference $\nu_M-n_M$ consists mainly of squares of primes and is of order $\sqrt M/\log M$. These squares cause the whole main term in (b).

The completion time has been studied before. Fern\'andez and Fern\'andez~\cite[Section~6.2]{FF} observed that completing the least common multiple is a coupon collector problem with one class of coupons for each prime, and that these classes are pairwise disjoint. For draws from $\{1,\dots,M\}$ their Corollary~6.7 gives the mean in Corollary~\ref{cor:completion}(a) with error $O(M/\log M)$. Their Theorem~6.6 gives the sharper estimate $M(\log\nu_M+\gamma_{\mathrm E})+O(\log M)$. Deleting draws equal to $1$ multiplies the expected number of draws by $(M-1)/M$, so both estimates hold here as well. See also their survey~\cite{FFsurvey}. Once the classes are known to be disjoint, the Gumbel limit in Corollary~\ref{cor:completion}(a) also follows from a theorem of Neal~\cite[Theorem~2.1]{Neal} on coupons with unequal probabilities. For equally likely coupons it is the classical theorem of Erd\H{o}s and R\'enyi~\cite{ER}, and the point process of all arrival times was studied by Ilienko~\cite{Ilienko}, who also gives the earlier history. Theorem~\ref{thm:process} is the arithmetic version, with the positions of the primes as marks.

\subsection{The end of normality}

Put
\[
\mu_k:=\EE\log Y_k,\qquad W_k:=\log Y_k-\mu_k,\qquad s_k^2:=\Var W_k .
\]
For a real random variable $Z$ let $\dK(Z):=\sup_x|\PP(Z\le x)-\Phi(x)|$, where $\Phi$ is the standard normal distribution function. For $\lambda>0$ let
\begin{equation}\label{eq:Slambda}
S_\lambda:=\sum_{i=1}^{N_\lambda}\frac1{U_i},
\end{equation}
where $N_\lambda$ is Poisson with mean $\lambda$ and $U_1,U_2,\dots$ are independent of $N_\lambda$ and of each other and uniform on $[\frac12,1]$. Then $\EE S_\lambda=2\lambda\log2$ and $\Var S_\lambda=2\lambda$. Put $\delta(\lambda):=\dK\bigl((S_\lambda-2\lambda\log2)/\sqrt{2\lambda}\bigr)$. This is positive, because $S_\lambda$ has an atom at $0$.

\begin{theorem}[Phase transition]\label{thm:phase}
Let $k=k(M)$ with $k/M\to\infty$. In each of the following cases $s_k^2\sim2\lambda_k/M^2$.
\begin{enumerate}
\item If $\lambda_k\to\infty$, then $W_k/s_k$ converges in law to the standard normal law and
\[
\dK(W_k/s_k)\sim\frac1{8\sqrt{\pi\lambda_k}} .
\]
\item If $\lambda_k\to\lambda\in(0,\infty)$, then $M\log(Y_k/P_M)$ converges to $S_\lambda$ in law and with all moments, and $\dK(W_k/s_k)\to\delta(\lambda)$.
\item If $\lambda_k\to0$, then $\PP(Y_k\ne P_M)\sim\lambda_k$, $W_k/s_k\to0$ in probability and $\dK(W_k/s_k)\to\frac12$.
\end{enumerate}
\end{theorem}

Part (a) follows from a uniform estimate.

\begin{theorem}[Distance to normality]\label{thm:sharp}
There is an absolute constant $M_0$ such that for all $M\ge M_0$ and all $k\ge M$ with $\lambda_k\ge1$,
\[
\dK(W_k/s_k)=\frac1{8\sqrt{\pi\lambda_k}}\Bigl(1+O\Bigl(\lambda_k^{-1/2}+e^{-k/M}+\frac1{\log M}\Bigr)\Bigr).
\]
\end{theorem}

Letting $M\to\infty$ with $\lambda_k\to\lambda\ge1$ from above and comparing with Theorem~\ref{thm:phase}(b), we get $\delta(\lambda)=\frac1{8\sqrt{\pi\lambda}}(1+O(\lambda^{-1/2}))$ for $\lambda\ge1$. So the two regimes fit together. With the results of~\cite{W}, normality is settled for all sample sizes.

\begin{corollary}\label{cor:classification}
Let $k=k(M)\ge1$ be any sequence of integers. As $M\to\infty$, $W_k/s_k$ converges in law to the standard normal law if and only if $k\to\infty$ and $\lambda_k\to\infty$.
\end{corollary}

The condition $\lambda_k\to\infty$ says that $\log M-\log\log M-k/M\to\infty$. So the normal limit is lost at the moment when only boundedly many primes are missing.

The distance to normality is also given by a single formula up to the end of the normal range. For $\kappa>0$ let
\[
B(\kappa):=\frac1{2\sinh\kappa},\qquad K_3(\kappa):=\sum_{j\ge1}\bigl(j+\tfrac12\bigr)e^{-\kappa j}(1-e^{-\kappa j})(1-2e^{-\kappa j}) .
\]

\begin{corollary}\label{cor:uniform}
Let $k=k(M)\ge\sqrt M(\log M)^2$ with $\lambda_k\to\infty$, and put $\kappa:=k/M$. Then
\[
\dK(W_k/s_k)\sim\frac{K_3(\kappa)}{6\sqrt{2\pi}\,B(\kappa)^{3/2}}\sqrt{\frac{\log k}M} .
\]
\end{corollary}

\begin{remark}
The function $K_3/B^{3/2}$ tends to infinity at $0$ and at $\infty$. Numerical minimization gives $\kappa\approx0.767$ and a minimum value of about $2.078$. Thus the leading term in Corollary~\ref{cor:uniform} predicts a minimum distance of about $0.138\sqrt{\log M/M}$ near $k=0.77M$.
\end{remark}

Figure~\ref{fig:distance} shows all regimes at once.

\begin{figure}[ht]
\centering
\includegraphics[width=0.88\textwidth]{figures/distance.pdf}
\caption{Estimated distance of the standardized $\log Y_k$ to the normal law at $M=10^5$ (Section~\ref{sec:numerics}). The solid curve shows the formula of Corollary~\ref{cor:uniform}, extended for comparison below its lower cutoff and into the transition range. The upper scale and the dashed compound Poisson curve use $\lambda_k\approx n_M e^{-k/M}$. As $\lambda_k\to0$ the distance tends to $\frac12$ from above.}
\label{fig:distance}
\end{figure}

\subsection{Method and related work}

When the integers of the range arrive in continuous time, each at rate $1$, the arrival times of the primes $p>\sqrt M$ are independent exponential variables, because no integer up to $M$ is divisible by two such primes. This gives Theorem~\ref{thm:process} and Corollary~\ref{cor:completion}. Theorems~\ref{thm:speed} and~\ref{thm:sharp} are about a fixed number of draws and need more. We remove the randomness of the number of draws by Fourier inversion. For Theorem~\ref{thm:sharp} we also compare $\log Y_k$ with a sum of independent variables, and find that the third cumulant determines the leading term of the distance. The plan of that proof is that of~\cite[Section~4]{W}. The estimates here are uniform in the growing ratio $k/M$, and they are simpler than those in~\cite{W}, because only frequencies up to a multiple of $M\log M$ matter. For these the equidistribution of the primes in $(M/2,M]$ is enough, and the large sieve argument of~\cite{W} is not needed.

The number of primes of $\PH$ missing from $L_k$ is the number of empty cells among $n$ equally likely cells in an occupancy scheme with one further cell. Its Poisson and normal limits are well known, see~\cite{KSC}. The arithmetic enters through the weights of the missing primes and through the smaller primes. Let $\mathcal R$ be the random set that keeps each integer of $\{1,\dots,M\}$ independently with probability $\theta$. Alsmeyer, Kabluchko and Marynych~\cite[Theorem~1.8]{AKM} proved that $(\log\lcm(1,\dots,M)-\log\lcm(\mathcal R))/\log M$ has a Poisson limit with mean $\lambda/2$ when $1-\theta\sim\lambda\log M/M$. For $k$ draws with $\lambda_k\to\lambda$, Theorem~\ref{thm:process} gives in the same way that $(\log\lcm(1,\dots,M)-\log L_k)/\log M$ has a Poisson limit with mean $\lambda$. For a central limit theorem for the log least common multiple under sampling with replacement from $\{1,\dots,M\}$, see~\cite[Theorem~3.6]{BIM}. When $k\to\infty$ and $k=o(M)$, the same limit holds with their normalization here. Conditioning on no draw being $1$ changes probabilities by at most $k/M=o(1)$.

\medskip
\noindent\textbf{Conventions.} $C,c,c_0,c_1,\dots$ denote positive absolute constants, and $C$ and $c$ may change from line to line. A constant that depends on a parameter $r$ is written $C_r$. $M_0$ denotes an absolute constant beyond which $M$ is taken to lie, and it may also change. Sums and products over $p$ run over primes $p\le M$, unless a smaller range is given. For $p\le M$ put
\[
m_p:=\lfloor M/p\rfloor,\qquad \pi_p:=\PP(p\mid X_1)=\frac{m_p}{M-1},\qquad q_p:=1-\pi_p,\qquad \alpha_p:=-\log\Bigl(1-\frac1p\Bigr).
\]
Then $1/p\le\alpha_p\le2/p$. We write $\rho_k:=(1-\frac1{M-1})^k$, so that $\lambda_k=n\rho_k$, and we often use
\begin{equation}\label{eq:D}
D_k:=\log(Y_k/P_M)=\sum_{p\le M}\alpha_p\one\{p\nmid L_k\}\ge0,\qquad W_k=D_k-\EE D_k .
\end{equation}

\section{Two lemmas on primes}

\begin{lemma}\label{lem:small}
\begin{enumerate}
\item For $p\le M$ and $k\ge1$ we have $\PP(p\nmid L_k)=q_p^k\le\rho_k^{m_p}$. If $T$ is a set of primes in $(\sqrt M,M]$, then $\PP(p\nmid L_k\text{ for all }p\in T)=\bigl(1-\sum_{p\in T}\pi_p\bigr)^k\le\prod_{p\in T}q_p^k$.
\item Let $r,j\ge0$ be integers and $0<\rho\le e^{-1}$. Then
\begin{equation}\label{eq:sums}
\sum_{\sqrt M<p\le M}\alpha_p^rm_p^j\rho^{m_p}\le C_{r,j}\,nM^{-r}\rho,\qquad\sum_{\sqrt M<p\le M/2}\alpha_p^rm_p^j\rho^{m_p}\le C_{r,j}\,nM^{-r}\rho^2 .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By Bernoulli's inequality $1-\frac{m_p}{M-1}\le(1-\frac1{M-1})^{m_p}$. No integer up to $M$ is divisible by two primes larger than $\sqrt M$, so the events $\{p\mid X_1\}$, $p\in T$, are disjoint, and $1-\sum_T\pi_p\le\prod_T(1-\pi_p)$.

(b) If $p>\sqrt M$ and $m_p=m$, then $\sqrt M<p\le M/m$. So there are at most $\pi(M/m)\le CM/(m\log M)\le Cn/m$ such primes. Moreover $\alpha_p\le2/p\le2(m_p+1)/M\le4m_p/M$. The two sums are therefore at most $C_r\,nM^{-r}\sum_mm^{r+j-1}\rho^m$ with $m\ge1$ and $m\ge2$, respectively.
\end{proof}

\begin{lemma}\label{lem:equi}
\begin{enumerate}
\item For every complex-valued $f\in C^1([\frac12,1])$,
\[
\frac1n\sum_{p\in\PH}f(p/M)=2\int_{1/2}^1f(u)\,du+O\Bigl(\frac{\|f\|_\infty}{\log M}+\frac{\|f'\|_\infty}{(\log M)^4}\Bigr).
\]
\item For every integer $r\ge1$ we have $\sum_{p\in\PH}\alpha_p^r=nM^{-r}\bigl(A_r+O_r(\frac1{\log M})\bigr)$ with $A_r:=2\int_{1/2}^1u^{-r}\,du$. In particular $A_1=2\log2$, $A_2=2$ and $A_3=3$.
\item For all $\eta>0$ and $C_1>0$ there are $c_1>0$, depending only on $\eta$, and $M_1$, depending on $\eta$ and $C_1$, such that for $M\ge M_1$
\[
\sum_{p\in\PH}\bigl(1-\cos(s\alpha_p)\bigr)\ge c_1n\qquad(\eta M\le|s|\le C_1M\log M).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By the prime number theorem $\pi(t)=\li(t)+O(t(\log t)^{-5})$, see~\cite[Ch.~II.4]{Tenenbaum}, and partial summation,
\[
\sum_{p\in\PH}f(p/M)=\int_{M/2}^M\frac{f(t/M)}{\log t}\,dt+O\Bigl(\frac{(\|f\|_\infty+\|f'\|_\infty)M}{(\log M)^5}\Bigr),
\]
and $1/\log t=(1+O(1/\log M))/\log M$ on the range of integration. Divide by $n$, which is the case $f=1$.

(b) This is the case $f(u)=u^{-r}$, because $\alpha_p=\frac1p+O(\frac1{p^2})$.

(c) Put $v:=s/M$ and $f(u):=1-\cos(v/u)$. Then $\|f'\|_\infty\le4|v|\le4C_1\log M$, and $s\alpha_p=vM/p+O(|v|/M)$. By (a) the sum in question is $n\bigl(g(v)+O(\frac{1+C_1}{\log M})\bigr)$ with $g(v):=2\int_{1/2}^1(1-\cos(v/u))\,du$. The even function $g$ is continuous, positive for $v\ne0$, and tends to $1$ as $|v|\to\infty$ by the Riemann--Lebesgue lemma. So it has a positive lower bound on $|v|\ge\eta$.
\end{proof}

\section{The last primes}

\subsection{Continuous time}\label{sec:clock}

Let every integer $j\in\{2,\dots,M\}$ arrive at the points of a Poisson process of rate $1$, independently for different $j$. The integers in the order of their arrival are independent and uniform, so we may take them as $X_1,X_2,\dots$. Let $N(t)$ be the number of arrivals up to time $t$. This is a Poisson process of rate $M-1$, and it is independent of the sequence $(X_i)$. The first arrival time of an element of a set $A$ is exponential with rate $|A|$, and for disjoint sets these times are independent.

For a prime $p\le M$ let $p^{a_p}$ be the largest power of $p$ that is at most $M$, let $\mathcal C_p$ be the set of multiples of $p^{a_p}$ in $\{2,\dots,M\}$, and let $b_p:=|\mathcal C_p|=\lfloor M/p^{a_p}\rfloor$. The sets $\mathcal C_p$ are pairwise disjoint~\cite[Section~6.2]{FF}. Indeed, if $p<p'$ and $j$ is a common multiple of $p^{a_p}$ and $p'$, then $j\ge p^{a_p}p'>p^{a_p+1}>M$. Let $\sigma_p$ be the first arrival time of an element of $\mathcal C_p$. The $\sigma_p$ are independent and exponential with rates $b_p$. Since $L_k=\lcm(1,\dots,M)$ if and only if each $\mathcal C_p$ contains one of the first $k$ draws,
\begin{equation}\label{eq:embedding}
C_M=N(\sigma^*),\qquad\sigma^*:=\max_{p\le M}\sigma_p .
\end{equation}
For $p\in\PH$ we have $\mathcal C_p=\{p\}$, $b_p=1$ and $T_p=N(\sigma_p)$. For $\sqrt M<p\le M/2$ we have $b_p=m_p\ge2$. There are $\pi(\sqrt M)$ further primes, and $b_p\ge1$ for them.

\begin{lemma}\label{lem:clock}
There is an event $\mathcal E$ with $\PP(\mathcal E)\ge1-3M^{-2}$ on which
\[
|T_p/M-\sigma_p|\le C\,\frac{\log M}{\sqrt M}\qquad\text{for all }p\in\PH .
\]
\end{lemma}

\begin{proof}
Let $\mathcal E$ be the event that $\sigma^*\le3\log M$ and $|N(t)-(M-1)t|\le5\sqrt M\log M$ for all $t\le3\log M$. The claim holds on $\mathcal E$, because $T_p=N(\sigma_p)$. We have $\PP(\sigma^*>3\log M)\le\pi(M)M^{-3}\le M^{-2}$. For $0<\theta\le1$ the processes $\exp\bigl(\pm\theta(N(t)-(M-1)t)-(M-1)t(e^{\pm\theta}\mp\theta-1)\bigr)$ are martingales, and $e^{\pm\theta}\mp\theta-1\le\theta^2$. By Doob's inequality the supremum of $|N(t)-(M-1)t|$ over $t\le3\log M$ exceeds $z$ with probability at most $2\exp(-\theta z+3\theta^2M\log M)$. For $\theta=M^{-1/2}$ and $z=5\sqrt M\log M$ this is $2M^{-2}$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:process}}

Let $\Xi_M^\circ:=\sum_{p\in\PH}\delta_{(\sigma_p-\log n,\,p/M)}$, and let $h\ge0$ be a continuous function on $(-\infty,\infty]\times[\frac12,1]$ with $h(x,u)=0$ for $x\le x_0$. The $\sigma_p$, $p\in\PH$, are independent with density $e^{-t}$ on $(0,\infty)$. So for $\log n>-x_0$
\[
\EE\exp\Bigl(-\int h\,d\Xi_M^\circ\Bigr)=\prod_{p\in\PH}\Bigl(1-\frac1nH(p/M)\Bigr),\qquad H(u):=\int_{x_0}^\infty\bigl(1-e^{-h(x,u)}\bigr)e^{-x}\,dx .
\]
The function $H$ is continuous and bounded. By Lemma~\ref{lem:equi}(a) and uniform approximation of $H$ by $C^1$ functions, $\frac1n\sum_{p\in\PH}H(p/M)\to2\int_{1/2}^1H(u)\,du$, and the product tends to $\exp(-2\int_{1/2}^1H(u)\,du)$. This is the Laplace functional of $\Xi$ at $h$, so $\Xi_M^\circ\to\Xi$ in law, see~\cite[Ch.~4]{Kallenberg}. On the event $\mathcal E$ of Lemma~\ref{lem:clock} every point of $\Xi_M$ is within $C(\log M)/\sqrt M$ of the corresponding point of $\Xi_M^\circ$. The function $h$ is uniformly continuous, and the expected number of points of $\Xi_M^\circ$ with first coordinate at least $x_0-1$ is at most $e^{1-x_0}$. Hence $\int h\,d\Xi_M-\int h\,d\Xi^\circ_M\to0$ in probability, and $\Xi_M\to\Xi$ in law.

For the last claim let $k:=\lceil M(\log n+x)\rceil$. Then $\rho_k\le e^{-k/(M-1)}\le e^{-x}/n$ for large $M$. By Lemma~\ref{lem:small} the probability that some $p\in(\sqrt M,M/2]$ does not divide $L_k$ is at most $\sum_{\sqrt M<p\le M/2}\rho_k^{m_p}\le Cn\rho_k^2$. If $p\le\sqrt M$ and some power $p^a\le M$ does not divide $L_k$, then none of the first $k$ draws lies in $\mathcal C_p$, which has probability $(1-\frac{b_p}{M-1})^k\le\rho_k$. So this happens for some $p\le\sqrt M$ with probability at most $\sqrt M\rho_k$. Both bounds tend to $0$, and the property persists for larger $k$. \qed

\subsection{Proof of Corollary~\ref{cor:completion}}

By Theorem~\ref{thm:process}, with probability tending to $1$, the last $r+1$ primes to arrive all belong to $\PH$ and $C_M=T^{(1)}$. To see this, choose $x$ so negative that $\Xi$ has more than $r$ points with first coordinate larger than $x$ with probability close to $1$. The map that takes a configuration to its $r+1$ points with the largest first coordinates is continuous at almost every realization of $\Xi$. So it suffices to study these points of $\Xi$. Let $x_1>x_2>\cdots$ be the first coordinates of the points of $\Xi$. They form a Poisson process with intensity $e^{-x}\,dx$, and the second coordinates are independent of them and of each other and uniform on $[\frac12,1]$. In particular $\PP(x_1\le x)=e^{-e^{-x}}$. This proves (b) and the limit law in (a). The numbers $\Gamma_j:=e^{-x_j}$ are the points of a Poisson process of rate $1$ on $(0,\infty)$ in increasing order. Conditional on $\Gamma_{r+1}$, the first $r$ times divided by $\Gamma_{r+1}$ are the order statistics of $r$ independent uniforms on $[0,1]$. Changing variables to $u_j=\Gamma_j/\Gamma_{j+1}$ gives joint density $r!\prod_{j=1}^r u_j^{j-1}=\prod_{j=1}^r j u_j^{j-1}$ on $(0,1)^r$. Thus the quotients are independent with distribution functions $u^j$, so the gaps $x_j-x_{j+1}=\log(\Gamma_{j+1}/\Gamma_j)$ are independent and exponential with means $1/j$. This proves (c).

For the moments in (a) note that $\sigma^*$ is the sum of the first $C_M$ waiting times between arrivals, and these are independent of $C_M$ and exponential with rate $M-1$. Therefore
\begin{equation}\label{eq:wald}
\EE C_M=(M-1)\,\EE\sigma^*,\qquad\Var C_M=(M-1)^2\Var\sigma^*-\EE C_M .
\end{equation}
Lemma~\ref{lem:clock} and its proof apply to $C_M=N(\sigma^*)$ in the same way as to $T_p=N(\sigma_p)$, so $\sigma^*-\log n$ has the same limit law as $C_M/M-\log n$. For $x\ge0$ we have $\PP(\sigma^*>\log n+x)\le\sum_pe^{-b_p(\log n+x)}\le Ce^{-x}$ and $\PP(\sigma^*\le\log n-x)\le\exp(-e^x)$. So all moments of $\sigma^*-\log n$ converge to those of the Gumbel law, whose mean is $\gamma_{\mathrm E}$ and whose variance is $\pi^2/6$. Insert this in~\eqref{eq:wald}. \qed

\subsection{Proof of Theorem~\ref{thm:speed}}\label{sec:speed}

Put $\nu:=\nu_M$ and $L:=\log M$. The interval $(M/2,M]$ contains at most one power of a given prime $p$, and if it contains one, then this is $p^{a_p}$. So $\nu$ is the number of primes $p\le M$ with $b_p=1$. The prime squares in $(M/2,M]$ and the higher powers, of which there are at most $M^{1/3}$, give
\begin{equation}\label{eq:squares}
\nu-n=\pi(\sqrt M)-\pi\bigl(\sqrt{M/2}\bigr)+O(M^{1/3})=(2-\sqrt2+o(1))\frac{\sqrt M}{L} .
\end{equation}

\medskip
\noindent\emph{A formula for a fixed number of draws.} Let $k\ge1$ be an integer and $\tau:=k/(M-1)$. In the model of Section~\ref{sec:clock} the number $N(\tau)$ is Poisson with mean $k$, and given $N(\tau)=k$ the arrivals up to time $\tau$ are $k$ independent uniform draws. The numbers of arrivals in the disjoint sets $\mathcal C_p$ up to time $\tau$ are independent Poisson variables with means $b_p\tau$, and the number of the other arrivals is Poisson with mean $\ell:=k-\tau\sum_pb_p$. So for $\zeta=e^{i\theta}$
\[
\EE\bigl[\zeta^{N(\tau)}\one\{\text{every }\mathcal C_p\text{ is hit}\}\bigr]=e^{\ell(\zeta-1)}\prod_p\bigl(e^{b_p\tau(\zeta-1)}-e^{-b_p\tau}\bigr)=e^{k(\zeta-1)}Q(\zeta)
\]
with $Q(\zeta):=\prod_p\bigl(1-e^{-b_p\tau\zeta}\bigr)$.
Multiplication by $e^{-ik\theta}$ and integration over $\theta$ give
\begin{equation}\label{eq:CMformula}
\PP(C_M\le k)=\frac1{I_0}\int_{-\pi}^\pi e^{k(e^{i\theta}-1-i\theta)}Q(e^{i\theta})\,d\theta,\qquad I_0:=\int_{-\pi}^\pi e^{k(e^{i\theta}-1-i\theta)}\,d\theta .
\end{equation}
Here $I_0=2\pi e^{-k}k^k/k!=\sqrt{2\pi/k}\,(1+O(1/k))$. Each factor $e^{b_p\tau(\zeta-1)}-e^{-b_p\tau}$ has modulus at most $1$, so the first integrand is at most $e^{-\ell(1-\cos\theta)}$ in modulus. We have $b_p=m_p$ for $p>\sqrt M$ and $b_p<p$ for $p\le\sqrt M$. Hence $\sum_pb_p=(\log2+o(1))M$ by Mertens' theorem, and $\ell\ge k/4$ for $M\ge M_0$. With $\theta_1:=(\log k)/\sqrt k$ and $1-\cos\theta\ge2\theta^2/\pi^2$, the part $|\theta|>\theta_1$ of the first integral is at most $Ck^{-10}$.

\medskip
\noindent\emph{Parameters.} Let $1/M\le y\le L$, $x:=-\log y$ and $k:=\lfloor M(\log\nu+x)\rfloor$. Since $\log\nu=L+O(\log L)$, we have $\frac12L\le\tau\le3L$ for $M\ge M_0$, and
\begin{equation}\label{eq:omega}
\omega:=\nu e^{-\tau}=y\Bigl(1-\frac LM+O\Bigl(\frac{\log L+|\log y|}M\Bigr)\Bigr)\le2L .
\end{equation}
In this proof $\mathcal R$ denotes any quantity bounded by $L^CM^{-3/2}$. For $j\le3$ the proof of Lemma~\ref{lem:small}(b), with $\rho=e^{-\tau}$, and the bound $\sqrt M$ for the number of primes $p\le\sqrt M$ give
\begin{equation}\label{eq:bsums}
\sum_{b_p\ge2}b_p^je^{-b_p\tau}\le C\,\frac{\omega^2L}M,\qquad\sum_{b_p\ge3}b_p^je^{-b_p\tau}=\mathcal R .
\end{equation}
Let $N_2$ be the number of primes $p$ with $b_p=2$. By the prime number theorem $\nu=\frac M{2L}(1+O(\frac1L))$ and $N_2=\pi(M/2)-\pi(M/3)+O(\sqrt M)=\frac M{6L}(1+O(\frac1L))$, so
\begin{equation}\label{eq:fivethirds}
\frac1{2\nu}+\frac{N_2}{\nu^2}=\frac{5L}{3M}\Bigl(1+O\Bigl(\frac1L\Bigr)\Bigr).
\end{equation}

\medskip
\noindent\emph{Expansion of $Q$.} Let $|\theta|\le\theta_1$. We have $b_p\le\sqrt M$ for all $p\le M$, so $b_p\tau(1-\cos\theta)\to0$ uniformly and $|\exp(-b_p\tau e^{i\theta})|\le2e^{-b_p\tau}$ for $M\ge M_0$. Taking the sum of the logarithms of the factors, with branches real at $\theta=0$, we obtain a smooth function $G(\theta):=\log Q(e^{i\theta})$, and $|G^{(3)}|\le C\sum_pb_p^3\tau^3e^{-b_p\tau}\le CL^3\omega$. The function $\log(1-\exp(-be^{i\theta}))$ has the first derivative $ib/(e^b-1)$ and the second derivative $b^2e^b/(e^b-1)^2-b/(e^b-1)$ at $\theta=0$. With~\eqref{eq:bsums} and~\eqref{eq:fivethirds} we get
\begin{gather*}
G(0)=\nu\log\Bigl(1-\frac\omega\nu\Bigr)+N_2\log\Bigl(1-\frac{\omega^2}{\nu^2}\Bigr)+\mathcal R=-\omega-\frac{5L}{3M}\,\omega^2+O\Bigl(\frac{\omega^2}M\Bigr)+\mathcal R,\\
G'(0)=i\tau\omega+O\Bigl(\frac{L^2\omega^2}M\Bigr),\qquad G''(0)=\tau^2\omega+O(\tau\omega)+O\Bigl(\frac{L^3\omega^2}M\Bigr).
\end{gather*}

\medskip
\noindent\emph{The integral.} Put $u:=\sqrt k\,\theta$, so $|u|\le\log k$. Then
\begin{gather*}
e^{k(e^{i\theta}-1-i\theta)}=e^{-u^2/2}\Bigl(1-\frac{iu^3}{6\sqrt k}+O\Bigl(\frac{u^4+u^6}k\Bigr)\Bigr),\\
X:=G(\theta)-G(0)=\frac{G'(0)}{\sqrt k}\,u+\frac{G''(0)}{2k}\,u^2+O\Bigl(\frac{L^3\omega|u|^3}{k^{3/2}}\Bigr).
\end{gather*}
Since $k\ge cML$, we have $|X|\le L^CM^{-1/2}$ and $e^X=1+X+\frac12X^2+\mathcal R$. We integrate against $e^{-u^2/2}(1-\frac{iu^3}{6\sqrt k}+\dots)$. The term $1$ gives $\sqrt k\,I_0$, up to $Ck^{-9}$. In the other terms odd powers of $u$ vanish, and $\int u^2e^{-u^2/2}du=\sqrt{2\pi}$, $\int u^4e^{-u^2/2}du=3\sqrt{2\pi}$. Division by $\sqrt k\,I_0$ gives
\[
\frac{\PP(C_M\le k)}{e^{G(0)}}=1+\frac{G''(0)+G'(0)^2-iG'(0)}{2k}+\mathcal R=1+\frac{\tau^2}{2k}(\omega-\omega^2)+O\Bigl(\frac\omega M\Bigr)+\mathcal R,
\]
because $\tau/k=1/(M-1)$. Here the errors $Ck^{-9}$ may be divided by $e^{G(0)}\ge M^{-3}$. Moreover $\frac{\tau^2}{2k}=\frac\tau{2(M-1)}=\frac L{2M}+O\bigl(\frac{\log L+|\log y|}M\bigr)$. We multiply by $e^{G(0)}$ and insert~\eqref{eq:omega}, which gives $e^{-\omega}=e^{-y}\bigl(1+\frac{Ly}M+O\bigl(\frac{y(\log L+|\log y|)}M\bigr)\bigr)+\mathcal R$. The functions $y^ie^{-y}$ and $y^i|\log y|e^{-y}$, $i\in\{1,2\}$, are bounded. As $1+\frac12=\frac32$ and $\frac12+\frac53=\frac{13}6$, we obtain
\begin{equation}\label{eq:second}
\PP\bigl(C_M\le M(\log\nu+x)\bigr)=e^{-y}+\frac LM\Bigl(\frac32y-\frac{13}6y^2\Bigr)e^{-y}+O\Bigl(\frac{\log L}M\Bigr),\qquad y=e^{-x},
\end{equation}
uniformly for $1/M\le y\le L$. For $y<1/M$ the left side and $e^{-y}$ lie in $[1-C\frac{\log L}M,1]$, and for $y>L$ they lie in $[0,C\frac{\log L}M]$. This follows from monotonicity and from~\eqref{eq:second} at the end points. So the supremum in (a) is $c_*\frac LM+O(\frac{\log L}M)$. The maximum that defines $c_*$ is attained at $y=(35+\sqrt{757})/26$.

\medskip
\noindent\emph{Counting only primes.} Put $\delta_M:=(\nu-n)/n$. By~\eqref{eq:squares} we have $\delta_M\sim2(2-\sqrt2)/\sqrt M$. Part (a) with $x-\log(\nu/n)$ in place of $x$ gives
\[
\PP\bigl(C_M\le M(\log n+x)\bigr)=e^{-(1+\delta_M)y}+O\Bigl(\frac LM\Bigr),\qquad e^{-y}-e^{-(1+\delta_M)y}=\delta_M\,ye^{-y}+O(\delta_M^2),
\]
uniformly in $x\in\RR$. Since $\max_{y\ge0}ye^{-y}=1/e$, the supremum in (b) is $\delta_M/e+O(L/M)$. \qed

\section{Many missing primes}\label{sec:normal}

In this section we prove Theorem~\ref{thm:sharp}. Here $\lambda$ denotes a quantity that depends on $M$ and $k$ and is close to $\lambda_k$, not a limit. Let $k\ge M\ge M_0$ and $\lambda_k\ge1$, and put
\[
\tau:=\frac k{M-1}\ge1,\quad\PL:=\{p:\sqrt M<p\le M\},\quad\beta_p:=e^{-\tau m_p},\quad\lambda:=ne^{-\tau},\quad\eps:=\frac{\lambda\tau^2}k .
\]
Since $\lambda_k\ge1$ we have $n^{-1}\le\rho_k\le e^{-\tau}$, so $\tau\le\log M$ and $k\le M\log M$. Moreover $\rho_k=e^{-\tau}(1+O(\tau/M))$, hence $\lambda_k=\lambda(1+O(\frac{\log M}M))$. From $k=(M-1)\tau$ we get
\begin{equation}\label{eq:eps}
\eps=\frac{n\,\tau e^{-\tau}}{M-1}\le\frac C{\log M},\qquad\frac\lambda k\le\frac C{\log M} .
\end{equation}

\subsection{Reduction and parameters}

Let $D':=\sum_{p\in\PL}\alpha_p\one\{p\nmid L_k\}$, and put
\begin{gather*}
m^\circ:=\sum_{p\in\PL}\alpha_p\beta_p,\qquad h:=\tau\sum_{p\in\PL}\alpha_pm_p\beta_p,\qquad\sigma^2:=\sum_{p\in\PL}\alpha_p^2\beta_p(1-\beta_p)-\frac{h^2}k,\\
\chi:=\sum_{p\in\PL}\alpha_p^3\beta_p(1-\beta_p)(1-2\beta_p),\qquad\gamma:=\frac\chi{\sigma^3} .
\end{gather*}

\begin{lemma}\label{lem:param}
\begin{enumerate}
\item We have $0\le h\le C\tau\lambda/M$, $c\sqrt\lambda/M\le\sigma\le C\sqrt\lambda/M$, and
\[
\sigma^2=\frac{2\lambda}{M^2}\Bigl(1+O\Bigl(e^{-\tau}+\frac1{\log M}\Bigr)\Bigr),\qquad\gamma=\frac3{2\sqrt2}\,\lambda^{-1/2}\Bigl(1+O\Bigl(e^{-\tau}+\frac1{\log M}\Bigr)\Bigr).
\]
\item We have $|\EE D'-m^\circ|\le C\eps/M$ and $|\Var D'-\sigma^2|\le C\eps/M^2$.
\item We have $\PP(D_k\ne D')\le e^{-c\sqrt M}$, and the means and the variances of $D_k$ and $D'$ differ by at most $e^{-c\sqrt M}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We use~\eqref{eq:sums} with $\rho=e^{-\tau}$. It gives the bound for $h$, and with~\eqref{eq:eps} $h^2/k\le C\lambda\eps/M^2\le C\lambda/(M^2\log M)$. The primes $p\in\PL$ with $p\le M/2$ contribute at most $C\lambda e^{-\tau}/M^r$ to the sums over $\alpha_p^r$, $r\in\{2,3\}$. For $p\in\PH$ we have $\beta_p=e^{-\tau}$, and Lemma~\ref{lem:equi}(b) gives $\sum_{\PH}\alpha_p^r\beta_p=\lambda M^{-r}(A_r+O(\frac1{\log M}))$. This proves the asymptotic formulas, with $\chi=3\lambda M^{-3}(1+O(e^{-\tau}+\frac1{\log M}))$. For the lower bound note that $\sum_{\PH}\alpha_p^2\beta_p(1-\beta_p)\ge(1-e^{-1})\lambda/M^2$.

(b) Here $q_p^k=\exp(k\log(1-\pi_p))$ with $k\pi_p=\tau m_p$ and $\pi_p\le\frac12$, so $|q_p^k-\beta_p|\le C\beta_p\tau^2m_p^2/k$. Summation with~\eqref{eq:sums} gives $|\EE D'-m^\circ|\le C\tau^2\lambda/(kM)$ and
\[
\sum_{p\in\PL}\alpha_p^2q_p^k(1-q_p^k)=\sum_{p\in\PL}\alpha_p^2\beta_p(1-\beta_p)+O(\eps/M^2).
\]
For $p\ne p'$ in $\PL$ the probability that neither divides $L_k$ is $(1-\pi_p-\pi_{p'})^k=(q_pq_{p'})^k(1-x)^k$ with $x=\pi_p\pi_{p'}/(q_pq_{p'})$. For $0\le x\le1$, Taylor's theorem gives $|(1-x)^k-1+kx|\le k(k-1)x^2/2$, even if $kx$ is large. Using $x=\pi_p\pi_{p'}(1+O(\pi_p+\pi_{p'}))$ and the preceding bound for $|q_p^k-\beta_p|$, we find
\[
(1-\pi_p-\pi_{p'})^k-(q_pq_{p'})^k=-\frac{\tau^2m_pm_{p'}}k\beta_p\beta_{p'}+O\Bigl(\frac{\tau^4}{k^2}m_p^3m_{p'}^3\beta_p\beta_{p'}\Bigr).
\]
Multiply by $\alpha_p\alpha_{p'}$ and sum over $p\ne p'$. The main terms give $-h^2/k$ up to the diagonal, which is at most $\frac{\tau^2}k\sum\alpha_p^2m_p^2\beta_p^2\le C\eps/M^2$. The error terms give at most $C\tau^4\lambda^2/(k^2M^2)=C\eps^2/M^2$.

(c) For $p\le\sqrt M$ we have $m_p\ge\sqrt M-1$, so by Lemma~\ref{lem:small}(a) $\PP(D_k\ne D')\le\sqrt M\,e^{-\tau(\sqrt M-1)}$. Both variables lie in $[0,M]$.
\end{proof}

\subsection{The characteristic function}

For real $s$ put $w_p:=e^{is\alpha_p}-1$, and for $|t|\le\pi$
\[
\psi(s,t):=\exp\bigl(k(e^{it}-1-it)\bigr)\prod_{p\in\PL}\bigl(1+w_p\exp(-\tau m_pe^{it})\bigr).
\]

\begin{lemma}\label{lem:formula}
For every real $s$
\begin{equation}\label{eq:formula}
\EE e^{isD'}=\frac1{I_0}\int_{-\pi}^\pi\psi(s,t)\,dt,\qquad I_0:=\int_{-\pi}^\pi\psi(0,t)\,dt=\sqrt{\frac{2\pi}k}\Bigl(1+O\Bigl(\frac1k\Bigr)\Bigr),
\end{equation}
and $|\psi(s,t)|\le\exp(-\frac k4(1-\cos t))$.
\end{lemma}

\begin{proof}
In the model of Section~\ref{sec:clock} let $N=N(\tau)$ be the number of arrivals up to time $\tau$, and let $N_p$ be the number of those divisible by $p$, for $p\in\PL$. The variables $N_p$ and $N_0:=N-\sum_{\PL}N_p$ are independent Poisson variables with means $\tau m_p$ and $\ell_0:=k-\tau\sum_{\PL}m_p$. With $z=e^{it}$ we get
\[
\EE\Bigl[z^N\exp\Bigl(is\sum_{p\in\PL}\alpha_p\one\{N_p=0\}\Bigr)\Bigr]=e^{\ell_0(z-1)}\prod_{p\in\PL}\bigl(e^{\tau m_p(z-1)}+w_pe^{-\tau m_p}\bigr)=e^{ikt}\psi(s,t).
\]
Given $N=k$, the $k$ arrivals are independent and uniform, so multiplication by $e^{-ikt}$ and integration over $t$ gives $\int\psi(s,t)\,dt=2\pi\,\PP(N=k)\,\EE e^{isD'}$. For $s=0$ this is $I_0=2\pi e^{-k}k^k/k!$, and Stirling's formula applies. Each factor of the product in the display is an expectation of a number of modulus $1$, so $|\psi(s,t)|\le|e^{\ell_0(z-1)}|=e^{-\ell_0(1-\cos t)}$. Finally $\sum_{\PL}m_p=M\sum_{\PL}\frac1p+O(\pi(M))=(\log2+o(1))M$ by Mertens' theorem, and $1-\log2>\frac14$, so $\ell_0\ge k/4$ for $M\ge M_0$.
\end{proof}

Put
\[
A(s):=-i\tau\sum_{p\in\PL}\frac{m_pw_p\beta_p}{1+w_p\beta_p},\qquad t_1:=\frac{\log k}{\sqrt k} .
\]
Note that $|w_p\beta_p|\le2/e<1$. The function $\psi(\cdot,0)=\prod_{\PL}(1+w_p\beta_p)$ is the characteristic function of a sum of independent variables $\alpha_p\xi_p$, where $\xi_p$ is a Bernoulli variable with mean $\beta_p$.

\begin{lemma}\label{lem:expand}
For real $s$ and $|t|\le t_1$
\[
\prod_{p\in\PL}\bigl(1+w_p\exp(-\tau m_pe^{it})\bigr)=\psi(s,0)\exp\bigl(tA(s)+t^2R(s,t)\bigr).
\]
With $\theta(s):=\min(1,|s|/M)$ we have $|A(s)|\le C\tau\lambda\,\theta(s)$, $|R(s,t)|\le C\tau^2\lambda\,\theta(s)$ and $|A(s)-sh|\le C\tau\lambda(s/M)^2$.
\end{lemma}

\begin{proof}
For $|t|\le t_1$ we have $\tau m_p(1-\cos t)\le\tau\sqrt M\,t_1^2\to0$ uniformly, so $|\exp(-\tau m_pe^{it})|\le1.1\beta_p$ for $M\ge M_0$, and $|1+w_p\exp(-\tau m_pe^{it})|\ge1-\frac{2.2}e>0$. Hence $f_p(t):=\log(1+w_p\exp(-\tau m_pe^{it}))$ is smooth, $f_p'(0)=-i\tau m_pw_p\beta_p/(1+w_p\beta_p)$, and $|f_p''|\le C\tau^2m_p^2|w_p|\beta_p$. Taylor's formula and~\eqref{eq:sums} give the formula and the bounds, because $|w_p|\le\min(2,|s|\alpha_p)$. For the last bound use $\frac{w_p}{1+w_p\beta_p}=is\alpha_p+O(s^2\alpha_p^2)$.
\end{proof}

\begin{lemma}\label{lem:cf}
There are absolute constants $\eta\in(0,\frac14]$ and $c_2>0$ with the following properties for $M\ge M_0$.
\begin{enumerate}
\item If $|s|\le\eta M$ and $v:=s/M$, then $|\psi(s,0)|\le e^{-2c_2\lambda v^2}$ and
\[
\Bigl|\EE e^{isD'}-\psi(s,0)\exp\Bigl(\frac{A(s)^2}{2k}\Bigr)\Bigr|\le\frac{C|v|}{\log M}\,e^{-c_2\lambda v^2}+Ck^{-9} .
\]
\item Let $C_1>0$. If $\eta M\le|s|\le C_1M\log M$ and $M\ge M_1(C_1)$, then $|\EE e^{isD'}|\le Ce^{-c_2\lambda}+Ck^{-9}$.
\end{enumerate}
The constant $\eta$ may be replaced by any smaller positive number, if $c_2$ is decreased and $M_0$ and $M_1(C_1)$ are increased accordingly.
\end{lemma}

\begin{proof}
Since $1-\cos t\ge2t^2/\pi^2$, Lemma~\ref{lem:formula} shows that the part $|t|>t_1$ of the integral in~\eqref{eq:formula} is at most $2\pi\exp(-(\log k)^2/(2\pi^2))\le Ck^{-10}$. After division by $I_0$ it is $O(k^{-9})$. For $|t|\le t_1$ put $u:=\sqrt k\,t$. There $k|t|^3\le1$, so
\[
\exp\bigl(k(e^{it}-1-it)\bigr)=e^{-u^2/2}(1+r(u)),\qquad|r(u)|\le C|u|^3k^{-1/2} .
\]
With $a:=A(s)/\sqrt k$ and $R=R(s,t)$ the integral over $|t|\le t_1$ is $k^{-1/2}\psi(s,0)J$, where
\[
J:=\int_{|u|\le\log k}e^{-u^2/2}(1+r(u))\,e^{X(u)}\,du,\qquad X(u):=au+\frac{R\,u^2}k .
\]
By Lemma~\ref{lem:expand}, $|a|\le C\sqrt{\lambda\eps}\,\theta(s)$ and $|R|/k\le C\eps\,\theta(s)$, because $\tau\lambda/\sqrt k=\sqrt{\lambda\eps}$ and $\tau^2\lambda/k=\eps$. We also use
\begin{equation}\label{eq:absphi}
|\psi(s,0)|\le\exp\Bigl(-\sum_{p\in\PL}\beta_p(1-\beta_p)(1-\cos(s\alpha_p))\Bigr),
\end{equation}
which follows from $|1+w_p\beta_p|^2=1-2\beta_p(1-\beta_p)(1-\cos(s\alpha_p))$.

(a) For $p\in\PH$ we have $|v|\le|s\alpha_p|\le4|v|\le1$, so $1-\cos(s\alpha_p)\ge v^2/3$, and~\eqref{eq:absphi} gives $|\psi(s,0)|\le e^{-2c_2\lambda v^2}$ if $2c_2\le(1-e^{-1})/3$. Write
\[
(1+r)e^X=e^{au}+r+e^{au}\bigl(e^{Ru^2/k}-1\bigr)+r(e^X-1).
\]
We integrate the four terms against $e^{-u^2/2}$ over $|u|\le\log k$. The first gives $\sqrt{2\pi}\,e^{a^2/2}$, up to an error $Ce^{|a|^2}k^{-10}$ from the tail. The second gives $\sqrt k\,I_0-\sqrt{2\pi}+O(k^{-9})$, by the case $s=0$. For the third we have $|e^{Ru^2/k}-1|\le C\eps|v|u^2e^{u^2/8}$ for $M\ge M_0$, so it contributes at most $C\eps|v|e^{C|a|^2}$. For the fourth, $|e^X-1|\le|X|e^{|X|}$ and $|X|\le C|v|(\sqrt{\lambda\eps}\,|u|+\eps u^2)$, so it contributes at most $C|v|(\sqrt{\lambda\eps}+\eps)k^{-1/2}e^{C|a|^2}$. By~\eqref{eq:eps} we have $\eps\le C/\log M$ and $\sqrt{\lambda\eps/k}\le C/\log M$. Altogether
\[
J=\sqrt{2\pi}\,e^{a^2/2}+\sqrt k\,I_0-\sqrt{2\pi}+O\Bigl(\Bigl(\frac{|v|}{\log M}+k^{-9}\Bigr)e^{C|a|^2}\Bigr).
\]
We divide by $\sqrt k\,I_0=\sqrt{2\pi}(1+O(k^{-1}))$. Since $|e^{a^2/2}-1|\le|a|^2e^{|a|^2}$ and $|a|^2/k\le C\lambda\eps|v|/k\le C|v|/\log M$, the result is $e^{a^2/2}$ with an error of the same form. Finally $|a|^2\le C\lambda v^2/\log M$, so that $|\psi(s,0)|e^{C|a|^2}\le e^{-c_2\lambda v^2}$ for $M\ge M_0$.

(b) Here $|X(u)|\le C\sqrt{\lambda\eps}\,|u|+\frac18u^2$ for $M\ge M_0$, and so $|J|\le Ce^{C\lambda\eps}\le Ce^{C\lambda/\log M}$. By~\eqref{eq:absphi} and Lemma~\ref{lem:equi}(c), $|\psi(s,0)|\le\exp(-(1-e^{-1})c_1\lambda)$. This proves (b) if also $2c_2\le(1-e^{-1})c_1$ and $M$ is large. Part (a) remains true when $c_2$ is decreased. The constant $C$ in (a) does not depend on $\eta$, and $c_1$ and $M_1$ in Lemma~\ref{lem:equi}(c) can be chosen for any given $\eta$. This proves the last statement.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:sharp}}

If $\lambda_k$ is bounded by an absolute constant, then the claim holds trivially because $\dK\le1$. So we may assume that $\lambda$ is larger than any given absolute constant. Put
\[
\Delta:=\frac1\lambda+\frac1{\sqrt\lambda\log M},\qquad f(x):=\EE\exp\Bigl(ix\,\frac{D'-\EE D'}\sigma\Bigr),\qquad g(x):=e^{-x^2/2}\Bigl(1-\frac{i\gamma x^3}6\Bigr).
\]
We use $s=x/\sigma$ and $v=s/M$. By Lemma~\ref{lem:param}(a), $c|x|/\sqrt\lambda\le|v|\le C|x|/\sqrt\lambda$.

\medskip
\noindent\emph{Small frequencies.} Let $|s|\le\eta M$. For $0\le\beta\le e^{-1}$ the function $y\mapsto\log(1+(e^{iy}-1)\beta)$ has a fourth derivative bounded by $C\beta$ on $\RR$. Its Taylor expansion at $0$ and~\eqref{eq:sums} give
\[
\psi(s,0)e^{-ism^\circ}=\exp\Bigl(-\frac{s^2}2\sum_{p\in\PL}\alpha_p^2\beta_p(1-\beta_p)-\frac{is^3\chi}6+O(\lambda v^4)\Bigr).
\]
By Lemma~\ref{lem:expand}, $A(s)^2-s^2h^2=O(\tau^2\lambda^2|v|^3)$, so $\frac{A(s)^2}{2k}=\frac{s^2h^2}{2k}+O(\lambda\eps|v|^3)$. Hence
\begin{equation}\label{eq:main}
\psi(s,0)\exp\Bigl(\frac{A(s)^2}{2k}-ism^\circ\Bigr)=\exp\Bigl(-\frac{x^2}2-\frac{i\gamma x^3}6+E\Bigr),\qquad|E|\le C(|x|^3+x^4)\Delta .
\end{equation}
More precisely $|E|\le C\bigl(\frac{x^4}\lambda+\frac{|x|^3}{\sqrt\lambda\log M}\bigr)$. Since $|x|\le C\eta\sqrt\lambda$ and $|\gamma|\le C\lambda^{-1/2}$, we can fix $\eta$ so small that $|\gamma x^3|/6+|E|\le x^2/4$ for $M\ge M_0$. For $z:=-\frac{i\gamma x^3}6+E$ we have $|e^z-1+\frac{i\gamma x^3}6|\le|E|+|z|^2e^{|z|}$. So~\eqref{eq:main} differs from $g(x)$ by at most $C(|x|^3+x^6)\Delta\,e^{-x^2/4}$. By Lemma~\ref{lem:param}(b) the replacement of $m^\circ$ by $\EE D'$ multiplies the characteristic function by $1+O(\eps|v|)=1+O(|x|\Delta)$. With Lemma~\ref{lem:cf}(a) we obtain
\begin{equation}\label{eq:smallx}
|f(x)-g(x)|\le C(|x|+x^6)\Delta\,e^{-cx^2}+Ck^{-9}\qquad(|x|\le\eta\sigma M).
\end{equation}

\noindent\emph{Smoothing.} The function $g$ is the Fourier--Stieltjes transform of $G(y):=\Phi(y)+\frac\gamma6(1-y^2)\phi(y)$, where $\phi:=\Phi'$. Let $T:=\sqrt\lambda\,\min(\sqrt\lambda,\log M)$, so that $1/T\le\Delta$. The signed comparison function $G$ has bounded variation, limits $0$ and $1$ at the two ends of the real line, and a uniformly bounded derivative. Its signed measure has finite absolute first moment. Esseen's smoothing inequality~\cite[Ch.~XVI.3]{Feller} therefore gives
\[
\sup_y\Bigl|\PP\Bigl(\frac{D'-\EE D'}\sigma\le y\Bigr)-G(y)\Bigr|\le\frac1\pi\int_{-T}^T\Bigl|\frac{f(x)-g(x)}x\Bigr|dx+\frac CT .
\]
For $|x|\le1/\lambda$ we have $|f(x)-1|\le Cx^2$ and $|g(x)-1|\le Cx^2$, so this range contributes at most $C/\lambda^2$. For $1/\lambda\le|x|\le\eta\sigma M$ the bound~\eqref{eq:smallx} gives $C\Delta+Ck^{-9}\log(C\lambda^2)\le C\Delta$. For $\eta\sigma M\le|x|\le T$ we have $|s|\le T/\sigma\le C_1M\log M$, and Lemma~\ref{lem:cf}(b) and the decay of $g$ show that the integrand is at most $C(e^{-c\lambda}+k^{-9})/|x|$. As $T/(\eta\sigma M)\le C\sqrt\lambda$, this range contributes at most $C(e^{-c\lambda}+k^{-9})\log(C\lambda)\le C\Delta$. So the left side is $O(\Delta)$.

\medskip
\noindent\emph{Conclusion.} By Lemma~\ref{lem:param}(b),(c) we have $s_k/\sigma=1+O(\eps/\lambda)+O(e^{-c\sqrt M})=1+O(\Delta)$. Moreover $\EE D_k-\EE D'=O(\sigma\Delta)$ and $\PP(D_k\ne D')=O(\Delta)$. For large $\lambda$ and $M$ we have $\frac12\le s_k/\sigma\le2$. Since $G'(y)$ and $yG'(y)$ are bounded, we get
\[
\sup_y\bigl|\PP(W_k/s_k\le y)-G(y)\bigr|\le C\Delta .
\]
The function $|1-y^2|\phi(y)$ has its maximum $1/\sqrt{2\pi}$ at $y=0$, so by Lemma~\ref{lem:param}(a)
\[
\dK(W_k/s_k)=\frac{|\gamma|}{6\sqrt{2\pi}}+O(\Delta)=\frac1{8\sqrt{\pi\lambda}}\Bigl(1+O\Bigl(e^{-\tau}+\frac1{\log M}\Bigr)\Bigr)+O(\Delta).
\]
Finally $e^{-\tau}\le e^{-k/M}$ and $\lambda=\lambda_k(1+O(\frac{\log M}M))$. \qed

\section{Few missing primes}\label{sec:few}

We split $D_k=D^{(1)}+D^{(2)}$, where $D^{(1)}$ is the sum over $p\in\PH$ and $D^{(2)}$ the sum over $p\le M/2$ in~\eqref{eq:D}.

\begin{lemma}\label{lem:few}
Let $k=k(M)$ be such that $\lambda_k$ is bounded.
\begin{enumerate}
\item For every integer $r\ge1$ we have $\EE(MD^{(2)})^r=o(\lambda_k)$. In particular $\PP(D^{(2)}\ne0)=o(\lambda_k)$.
\item If $\lambda_k\to\lambda\in(0,\infty)$, then the number of primes of $\PH$ that do not divide $L_k$ converges in law to a Poisson variable with mean $\lambda$, and $MD^{(1)}$ converges to $S_\lambda$ in law and with all moments.
\end{enumerate}
\end{lemma}

\begin{proof}
Note that $\rho_k=\lambda_k/n\to0$.

(a) Let $R_1$ be the part of $MD^{(2)}$ that comes from primes $p>\sqrt M$, and $R_2$ the rest. Expand $R_1^r$ and group the terms by the number $j$ of distinct primes. By Lemma~\ref{lem:small}
\[
\EE R_1^r\le C_r\sum_{j=1}^r\ \sum_{r_1+\dots+r_j=r}\ \prod_{i=1}^j\ \sum_{\sqrt M<p\le M/2}(M\alpha_p)^{r_i}\rho_k^{m_p}\le C_r\sum_{j=1}^r(n\rho_k^2)^j\le C_r\,\lambda_k\rho_k .
\]
Further $R_2\le M^2$ and $\PP(R_2\ne0)\le\sqrt M\,\rho_k^{\sqrt M-1}$, so $\EE R_2^r=o(\rho_k^2)$. This proves the first claim. Each nonzero term $M\alpha_p$ is at least $1$, so the second claim is the case $r=1$ and Markov's inequality.

(b) Here $k=O(M\log M)$. For distinct $p_1,\dots,p_j\in\PH$ Lemma~\ref{lem:small}(a) gives
\[
\PP(p_i\nmid L_k\text{ for every }1\le i\le j)=\Bigl(1-\frac j{M-1}\Bigr)^k=\rho_k^j\Bigl(1+O_j\Bigl(\frac k{M^2}\Bigr)\Bigr).
\]
We expand $(MD^{(1)})^r$ and group the terms by set partitions of $\{1,\dots,r\}$. With Lemma~\ref{lem:equi}(b), and since the requirement that the primes are distinct changes the sums by a factor $1+O_r(1/n)$, we get
\[
\EE(MD^{(1)})^r\to\sum_{\{B_1,\dots,B_j\}}\ \prod_{i=1}^j\lambda A_{|B_i|},
\]
where the sum is over all set partitions. As $A_i=\EE U_1^{-i}$, the limit is $\EE S_\lambda^r$. The law of $S_\lambda$ has finite exponential moments and is determined by its moments, which proves the claim for $MD^{(1)}$. With $1$ in place of $M\alpha_p$ and of $A_i$ we get the claim for the number of missing primes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:phase}]
(a) For large $M$ Theorem~\ref{thm:sharp} applies and gives the distance. By Lemma~\ref{lem:param}, $s_k^2\sim\sigma^2\sim2\lambda_k/M^2$.

(b) By Lemma~\ref{lem:few}, $MD_k=M\log(Y_k/P_M)$ converges to $S_\lambda$ in law and with all moments. So $M\EE D_k\to2\lambda\log2$ and $M^2s_k^2\to2\lambda$. Let $F_M$ and $F$ be the distribution functions of $MD_k$ and $S_\lambda$. Both vanish on $(-\infty,0)$. By Lemma~\ref{lem:few}, $F_M(0)=\PP(D_k=0)\to e^{-\lambda}=F(0)$. The function $F$ is continuous on $[0,\infty)$, since each $1/U_i$ has a density. As the $F_M$ are monotone, $F_M\to F$ uniformly on $\RR$. The functions $\Phi\bigl((y-M\EE D_k)/(Ms_k)\bigr)$ converge uniformly in $y$ to $\Phi\bigl((y-2\lambda\log2)/\sqrt{2\lambda}\bigr)$, and $\dK(W_k/s_k)\to\delta(\lambda)$ follows.

(c) By Lemma~\ref{lem:small}(a) and the inclusion--exclusion inequalities, the probability that some prime of $\PH$ is missing lies between $\lambda_k-\frac12\lambda_k^2$ and $\lambda_k$. With Lemma~\ref{lem:few}(a), $\PP(Y_k\ne P_M)\sim\lambda_k$. By Lemma~\ref{lem:equi}(b)
\[
\EE(MD^{(1)})^2=\sum_{p\in\PH}(M\alpha_p)^2\rho_k+O(\lambda_k^2)=(2+o(1))\lambda_k,\qquad\EE MD^{(1)}=O(\lambda_k).
\]
With Lemma~\ref{lem:few}(a) and the Cauchy--Schwarz inequality we get $M^2s_k^2\sim2\lambda_k$ and $M\EE D_k=O(\lambda_k)$. On the event $\{Y_k=P_M\}$, whose probability tends to $1$, we have $W_k/s_k=-e_k$ with $e_k:=\EE D_k/s_k=O(\sqrt{\lambda_k})\to0$. So $W_k/s_k\to0$ in probability. Since $D_k\ge0$, the distribution function of $W_k/s_k$ is $0$ to the left of $-e_k$ and at least $1-o(1)$ from $-e_k$ on, while $\Phi(-e_k)\to\frac12$. Thus $\dK(W_k/s_k)\to\frac12$. In fact $\EE(MD_k)\sim 2\lambda_k\log 2$ by Lemmas~\ref{lem:equi}(b) and~\ref{lem:few}(a), so $e_k\sim\sqrt{2\lambda_k}\log 2$. At $-e_k$ the discrepancy is $1-\lambda_k+o(\lambda_k)-\Phi(-e_k)=\frac12+(\log 2/\sqrt{\pi}+o(1))\sqrt{\lambda_k}$, which explains the approach from above in Figure~\ref{fig:distance}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:classification}]
Suppose that $k\to\infty$ and $\lambda_k\to\infty$. Every subsequence has a further subsequence along which $k/M$ is bounded or tends to infinity. In the first case $W_k/s_k$ converges to the normal law by~\cite[Theorem~1.5(a)]{W}, in the second by Theorem~\ref{thm:phase}(a).

If $k$ does not tend to infinity, then $k$ takes some fixed value along a subsequence, and by~\cite[Theorem~1.5(c)]{W} the limit along it is not normal. If $\lambda_k$ does not tend to infinity, then $\lambda_k\to\lambda\in[0,\infty)$ along a subsequence. Then $k/M\to\infty$ along it, because $\lambda_k\to\infty$ whenever $k/M$ stays bounded, and by Theorem~\ref{thm:phase}(b),(c) the limit is not normal.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:uniform}]
We may again pass to subsequences. If $\kappa$ is bounded, the claim is part of~\cite[Theorem~1.5(b)]{W}. If $\kappa\to\infty$, then $K_3(\kappa)\sim\frac32e^{-\kappa}$ and $B(\kappa)\sim e^{-\kappa}$. Then $k\ge M$, and $\lambda_k\to\infty$ implies $k\le M\log M$, so $\log k\sim\log M$, and $\lambda_k\sim\frac M{2\log M}e^{-\kappa}$. The right side of the claim is therefore asymptotic to
\[
\frac{e^{\kappa/2}}{4\sqrt{2\pi}}\sqrt{\frac{\log M}M}\sim\frac1{4\sqrt{2\pi}}\cdot\frac1{\sqrt{2\lambda_k}}=\frac1{8\sqrt{\pi\lambda_k}},
\]
and Theorem~\ref{thm:phase}(a) applies.
\end{proof}

\section{Numerical values}\label{sec:numerics}

\subsection{Distance to normality}

Table~\ref{tab:distance} and Figure~\ref{fig:distance} compare the theorems with the law of $\log Y_k$ at $M=10^5$, where $n=4459$. In the last six rows $k$ is the integer for which $\lambda_k$ is closest to $10$, $5$, $2$, $1$, $\frac12$ and $\frac1{10}$. The entries and plotted points are numerical estimates. None is used in a proof. We used~\eqref{eq:formula} for exactly $k$ draws, omitting primes up to $\sqrt M$. At the smallest plotted $k=10^4$, the probability that any omitted prime is missing is at most $65\exp(-319k/99999)<10^{-12}$.

For $\lambda_k\ge25$ we used truncated Fourier inversion, retaining terms with $e^{-k m_p/(M-1)}>10^{-18}$ and evaluating the discrepancy on a grid in $[-5,5]$. For smaller $\lambda_k$ we retained $m_p\le8$, rounded $M\alpha_p$ to multiples of $1/256$ and used a discrete Fourier transform. We used the moments of this rounded law and the midpoint of each jump at a positive argument, evaluating both sides of the atom at $0$. We used the same mesh and midpoint convention for the compound Poisson approximation. At $k=5M$ the two methods for the fixed sample size agree to all digits shown in the table. The program is included as an ancillary file.

\begin{table}[!ht]
\centering
\begin{tabular}{rrccc}
\toprule
$k$ & $\lambda_k$ & $\dK(W_k/s_k)$ & $1/(8\sqrt{\pi\lambda_k})$ & $\delta(\lambda_k)$\\
\midrule
$100000$ & $1640.3$ & $0.00146$ & $0.00174$ & $0.00174$\\
$200000$ & $603.4$ & $0.00245$ & $0.00287$ & $0.00287$\\
$300000$ & $222.0$ & $0.00441$ & $0.00473$ & $0.00473$\\
$400000$ & $81.7$ & $0.00759$ & $0.00780$ & $0.00781$\\
$500000$ & $30.0$ & $0.01274$ & $0.01287$ & $0.01288$\\
$610000$ & $10.0$ & $0.0223$ & $0.0223$ & $0.0224$\\
$679314$ & $5.0$ & $0.0312$ & $0.0315$ & $0.0313$\\
$770942$ & $2.0$ & $0.0828$ & $0.0499$ & $0.0828$\\
$840255$ & $1.0$ & $0.2043$ & $0.0705$ & $0.2044$\\
$909569$ & $0.5$ & $0.3624$ & $0.0997$ & $0.3624$\\
$1070510$ & $0.1$ & $0.5265$ & $0.2230$ & $0.5266$\\
\bottomrule
\end{tabular}
\caption{Estimated distance to the normal law at $M=10^5$, with the asymptotic value of Theorem~\ref{thm:phase}(a) and the compound Poisson value of Theorem~\ref{thm:phase}(b).}
\label{tab:distance}
\end{table}

The bend in Figure~\ref{fig:distance} has a simple cause. For small $\lambda$ the largest deviation occurs at the lower end of the distribution. There $S_\lambda\ge0$ has an atom of mass $e^{-\lambda}$ at $0$, while the approximating normal law gives mass $\Phi(-\sqrt{2\lambda}\,\log2)$ to the negative numbers.

\subsection{The completion time}

Table~\ref{tab:completion} gives the mean and variance of $C_M$. They follow from~\eqref{eq:wald} and the product formula for the distribution function of $\sigma^*$ by numerical integration. Table~\ref{tab:speed} concerns Theorem~\ref{thm:speed}. We evaluated~\eqref{eq:CMformula} by quadrature. For each centering we took $6000$ equally spaced values of $x$ in $[-2.6,7]$, formed the corresponding integer $k$ by rounding down, and compared the constant distribution function on each sampled step with the Gumbel law at both ends of that step. The third column is the quantity $\delta_M/e$ from the proof of part (b). Its limiting form in the fourth column is approached slowly, because the primes near $\sqrt M$ are not yet close to their asymptotic density. In the last column the limit is $c_*=0.8055\dots$ by part (a), with relative error $O(\log\log M/\log M)$.

\begin{table}[!ht]
\centering
\begin{tabular}{rrrccc}
\toprule
$M$ & $n_M$ & $\nu_M$ & $\EE C_M/M$ & $\log\nu_M+\gamma_{\mathrm E}$ & $\Var C_M/M^2$\\
\midrule
$10^3$ & $73$ & $79$ & $4.9526$ & $4.9467$ & $1.6152$\\
$10^4$ & $560$ & $569$ & $6.9219$ & $6.9211$ & $1.6409$\\
$10^5$ & $4459$ & $4483$ & $8.9854$ & $8.9853$ & $1.6444$\\
$10^6$ & $36960$ & $37010$ & $11.0962$ & $11.0962$ & $1.6449$\\
$10^7$ & $316066$ & $316194$ & $13.2413$ & $13.2413$ & $1.6449$\\
\bottomrule
\end{tabular}
\caption{Mean and variance of the completion time. The limit of the last column is $\pi^2/6=1.6449\dots$}
\label{tab:completion}

\bigskip
\begin{tabular}{rccccc}
\toprule
$M$ & $d_n$ & $(\nu_M-n_M)/(e\,n_M)$ & $2(2-\sqrt2)/(e\sqrt M)$ & $d_\nu$ & $d_\nu M/\log M$\\
\midrule
$10^3$ & $3.26\cdot10^{-2}$ & $3.02\cdot10^{-2}$ & $1.36\cdot10^{-2}$ & $5.83\cdot10^{-3}$ & $0.845$\\
$10^4$ & $6.27\cdot10^{-3}$ & $5.91\cdot10^{-3}$ & $4.31\cdot10^{-3}$ & $7.77\cdot10^{-4}$ & $0.844$\\
$10^5$ & $2.02\cdot10^{-3}$ & $1.98\cdot10^{-3}$ & $1.36\cdot10^{-3}$ & $9.68\cdot10^{-5}$ & $0.841$\\
$10^6$ & $5.02\cdot10^{-4}$ & $4.98\cdot10^{-4}$ & $4.31\cdot10^{-4}$ & $1.16\cdot10^{-5}$ & $0.840$\\
$10^7$ & $1.50\cdot10^{-4}$ & $1.49\cdot10^{-4}$ & $1.36\cdot10^{-4}$ & $1.35\cdot10^{-6}$ & $0.836$\\
\bottomrule
\end{tabular}
\caption{Numerical estimates of the suprema $d_n$ in Theorem~\ref{thm:speed}(b) and $d_\nu$ in Theorem~\ref{thm:speed}(a).}
\label{tab:speed}
\end{table}

In $10\,000$ direct simulations with $M=10^4$ the mean of $C_M/M$ was $6.915$ with standard error $0.013$, and the first three waiting times $(T^{(j)}-T^{(j+1)})/M$ had means $0.998$, $0.503$ and $0.332$, compared with the limits $1$, $\frac12$ and $\frac13$ in Corollary~\ref{cor:completion}(c). Integrating over the last arrival among the primes of $\PH$ gives an estimated probability $0.0013$ that $p^*\le M/2$. This calculation omits primes up to $100$. For any one of them the first divisibility time in the continuous model has rate $m_p\ge100$ and is independent of the $560$ clocks in $\PH$. The probability that it exceeds all these clocks is $\int_0^\infty m_pe^{-m_pt}(1-e^{-t})^{560}\,dt=\binom{560+m_p}{m_p}^{-1}$. The total error from this omission is at most $25/\binom{660}{100}<10^{-119}$.

\section{Further questions}\label{sec:questions}

\begin{enumerate}[label=\arabic*., leftmargin=2em]
\item What is the distance to normality of $\log L_k$ when $k/M\to\infty$? The missing primes of $\PH$ now have the weights $\log p=\log M+O(1)$, which are nearly equal. The number of missing primes takes integer values, and this lattice effect competes with the skewness that decides Theorem~\ref{thm:sharp}.
\item For which other sampling laws on $\{2,\dots,M\}$ is the last prime spread over an interval of length of order $M$, as in Corollary~\ref{cor:completion}(b)?
\end{enumerate}


\begingroup
\small
\begin{thebibliography}{99}
\setlength{\itemsep}{4pt plus 1pt minus 1pt}

\bibitem{AKM}
G.~Alsmeyer, Z.~Kabluchko and A.~Marynych, Limit theorems for the least common multiple of a random set of integers, \href{https://doi.org/10.1090/tran/7871}{Trans. Amer. Math. Soc. 372 (2019), 4585--4603}.

\bibitem{BIM}
D.~Buraczewski, A.~Iksanov and A.~Marynych, Central limit theorem for the least common multiple of a uniformly sampled $m$-tuple of integers, \href{https://doi.org/10.1016/j.jnt.2021.06.012}{J. Number Theory 233 (2022), 301--336}.

\bibitem{ER}
P.~Erd\H{o}s and A.~R\'enyi, On a classical problem of probability theory, \href{https://real.mtak.hu/201134/}{Magyar Tud. Akad. Mat. Kutat\'o Int. K\"ozl. 6 (1961), 215--220}.

\bibitem{Feller}
W.~Feller, An Introduction to Probability Theory and Its Applications, Vol.~II, 2nd ed., \href{https://www.wiley.com/en-ie/Edition-p-9780471257097}{Wiley, New York, 1971}.

\bibitem{FF}
J.~L.~Fern\'andez and P.~Fern\'andez, On the probability distribution of the gcd and lcm of $r$-tuples of integers, Preprint \href{https://arxiv.org/abs/1305.0536}{arXiv:1305.0536 (2013)}.

\bibitem{FFsurvey}
J.~L.~Fern\'andez and P.~Fern\'andez, Divisibility properties of random samples of integers, \href{https://doi.org/10.1007/s13398-020-00960-x}{Rev. R. Acad. Cienc. Exactas F\'is. Nat. Ser. A Mat. RACSAM 115 (2021), Article~26}.

\bibitem{Ilienko}
A.~Ilienko, Convergence of point processes associated with coupon collector's and Dixie cup problems, \href{https://doi.org/10.1214/19-ECP263}{Electron. Commun. Probab. 24 (2019), no.~51, 1--9}.

\bibitem{Kallenberg}
O.~Kallenberg, Random Measures, Theory and Applications, Probability Theory and Stochastic Modelling 77, \href{https://doi.org/10.1007/978-3-319-41598-7}{Springer, Cham, 2017}.

\bibitem{KSC}
V.~F.~Kolchin, B.~A.~Sevast'yanov and V.~P.~Chistyakov, Random Allocations, \href{https://books.google.com/books/about/Random_Allocations.html?id=jxjvAAAAMAAJ}{V.~H.~Winston \& Sons, Washington, DC, 1978}.

\bibitem{Neal}
P.~Neal, The generalised coupon collector problem, \href{https://doi.org/10.1239/jap/1222441818}{J. Appl. Probab. 45 (2008), 621--629}.

\bibitem{Tenenbaum}
G.~Tenenbaum, Introduction to Analytic and Probabilistic Number Theory, 3rd ed., Graduate Studies in Mathematics 163, \href{https://doi.org/10.1090/gsm/163}{American Mathematical Society, Providence, RI, 2015}.

\bibitem{W}
M.~Wakid, Coprime density of random least common multiples: Mean, variance and sharp distance to normality, Preprint, \href{https://hexagonmath.org/2612.10660v1}{Hexagon 2612.10660v1 (2026)}.

\end{thebibliography}
\endgroup
\end{document}